\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T^3}
\newcommand{\eps}{\varepsilon}
\newcommand{\avg}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\st}[1]{\lVert #1\rVert_{\mathrm{st}}}
\newcommand{\dual}[1]{\lVert #1\rVert_{-1}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\vt}{\vartheta}
\newcommand{\GG}{\mathcal G}
\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathcal C}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\title[Nearly isotropic radiation and average acceleration]{Nearly isotropic radiation limits\\ the average acceleration of a dust universe}
\author{Chris Ozols}
\date{January 5, 2027}

\begin{document}

\begin{abstract}
Regions of a universe that expand at different rates change their shares of the volume. So the cube root $a$ of the volume of space can accelerate although no small region does. We ask whether this can last while the observers moving with the matter see nearly isotropic radiation. We consider irrotational dust of nonnegative density with zero cosmological constant on a three-torus with any smooth metric, for proper times $0\le t\le1$ and smooth up to both ends. The radiation is a symmetric trace-free tensor that is conserved by itself. It may be a test field or a source of gravity. For the dust observers its energy density $E$ is nonnegative and has a positive mean $E_*$ on the slice $t=1/2$. If the radiation gravitates, its anisotropic stress is at most $\kappa E$, which holds for photons with $\kappa=\sqrt{2/3}$. Let $\eps$ be the sum of the space-time $L^2$ norms of its energy flux and its anisotropic stress, normalized by the volume of the slice $t=1/2$ and divided by $E_*$. Let $D\ge1$ be a Poincar\'e constant of this slice. We show that the integrals of $\chi Q$ and $3\chi a''/a$ are at most $K(D\eps)^{2/5}$. Here $Q$ is the backreaction in Buchert's averaged equation, $\chi\ge0$ is a fixed smooth cutoff with support in $(0,1)$, and $K$ depends only on $\chi$ and $\kappa$. No upper bound on the energy density, the flux, the density of the dust, the curvature, the expansion rate or any derivative is assumed. So if one of the integrals stays above a fixed positive number while $\eps$ tends to zero, then the first positive Laplace eigenvalue of the slice $t=1/2$ is $O(\eps^2)$. If $D\eps$ tends to zero, then $a''/a$ cannot stay above a fixed positive number on a fixed time interval. The theorems have been proved in Lean~4. The question and the proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Consider a universe filled with freely falling matter. Parts of space that expand faster gain a larger share of the volume. Because of this, the cube root $a$ of the total volume can accelerate although every small region decelerates, and without a cosmological constant. This effect of averaging is known as backreaction~\cite{Buc00}. It has been discussed as a possible explanation of the observed acceleration of the universe; see~\cite{Ras06}. Green and Wald~\cite{GW11} showed that inhomogeneities of short wavelength around a smooth background cannot imitate dark energy if matter satisfies the weak energy condition. Here we assume no background and use another observation: the microwave background reaches us almost equally warm from all directions. We ask whether $a$ can keep accelerating while all observers who move with the matter see nearly isotropic radiation.

For the following class of models the answer is no under two conditions. First, the energy density of the radiation, in the space-time $L^2$ norm, is at most a fixed multiple of its mean at the middle of the time interval. Second, the first positive Laplace eigenvalue of space at that time is not small. It is small, for example, if a fixed metric is enlarged by a large factor, or if space nearly falls apart into two pieces. The matter is irrotational dust of nonnegative density on a three-torus with any smooth metric. The cosmological constant is zero, proper time runs from $0$ to $1$, and everything is smooth up to both ends. The radiation is a symmetric trace-free tensor that is conserved by itself. It may be a test field, or it may gravitate. The dust observers measure its energy density $E$, its energy flux and its anisotropic stress. We assume that $E\ge0$ and that the mean $E_*$ of $E$ over the slice $t=1/2$ is positive. Only if the radiation gravitates, we also assume that its anisotropic stress is at most $\kappa E$. Photons satisfy this with $\kappa=\sqrt{2/3}$.

Let $\eps$ be the space-time $L^2$ norm of the flux plus that of the anisotropic stress, normalized by the volume of the slice $t=1/2$ and divided by $E_*$; see~\eqref{eq:d}. Let $D\ge1$ be a Poincar\'e constant of this slice. Then the integral of $3a''/a$ against a fixed smooth cutoff in time is at most $K(D\eps)^{2/5}$, where $K$ depends only on the cutoff and $\kappa$. The same bound holds for the backreaction $Q$, which is $3a''/a$ without the mean attraction of the dust and the radiation (Theorem~\ref{thm:main}). If one of these integrals stays above a fixed positive number while $\eps$ tends to zero, then the first positive Laplace eigenvalue of the slice $t=1/2$ tends to zero at least as fast as $\eps^2$ (Theorem~\ref{thm:gap}). If $D\eps$ tends to zero, then sustained acceleration is excluded in the limit. This covers the case that $\eps$ tends to zero and the metrics are uniformly comparable with a flat one (Theorem~\ref{thm:no}). No upper bound on $E$, the flux, the density of the dust, the curvature, the expansion rate or any derivative is assumed.

The case of exact isotropy is well understood. If all observers moving with expanding dust see exactly isotropic collisionless radiation, then the universe is homogeneous and isotropic. This goes back to Ehlers, Geren and Sachs~\cite{EGS68}; see~\cite{CM10} for the version with dust. For nearly isotropic radiation, the bounds of Stoeger, Maartens and Ellis~\cite{SME95,MES95} on shear and inhomogeneity also assume bounds on derivatives of the multipoles of the radiation. The smallness of the multipoles does not imply these~\cite[Section~2.2]{CM10}, and without them nearly isotropic radiation does not make the universe nearly homogeneous and isotropic~\cite{LNS22,New26}. R\"as\"anen~\cite[p.~11]{Ras06} pointed out that the isotropy of the background seems to exclude the variance of the expansion rate that acceleration needs, but that this is not clear. Our results say that a small flux and a small anisotropic stress, without any bound on derivatives, do limit the average acceleration, in terms of a Poincar\'e constant of one slice. So the theorems are about two moments of the radiation, in relation to $E_*$. If all dust observers see a nearly isotropic sky, then these moments are small, provided that the quotient of the space-time $L^2$ norm of $E$ and $E_*$ is bounded. We explain this after the theorems. A theorem of Maeda~\cite{Mae26a} has a similar message under different assumptions. We compare the results at the end of this introduction.

\subsection*{Setting}
The speed of light is $1$, and the unit of time is the length of the time interval that we consider. Let $\T=\R^3/\mathbb Z^3$. On $[0,1]\times\T$ we consider a metric
\begin{equation}\label{eq:metric}
g=-dt^2+h_{ij}(t,x)\,dx^i\,dx^j ,
\end{equation}
where $h$ is positive definite, and dust with density $\rho\ge0$ and velocity $u=\partial_t$. So $t$ is the proper time of the dust, and the dust is irrotational. The radiation is a tensor $T^{ab}$ with
\begin{equation}\label{eq:radiation}
T^{ab}=T^{ba},\qquad g_{ab}T^{ab}=0,\qquad \nabla_bT^{ab}=0 .
\end{equation}
Let $G>0$ and $s\ge0$. We assume the field equations
\begin{equation}\label{eq:einstein}
R_{ab}=8\pi G\rho\,\bigl(u_au_b+\tfrac12g_{ab}\bigr)+s\,T_{ab}.
\end{equation}
The number $s$ is the strength of the gravity of the radiation. For $s=0$ the radiation is a test field. For $s=8\pi G$ these are Einstein's equations $G_{ab}=8\pi G(\rho\,u_au_b+T_{ab})$ for dust and radiation without cosmological constant, because $T$ has no trace. All $h_{ij}$, $\rho$ and $T^{ab}$ are smooth on $[0,1]\times\T$, including both ends. The dust observers measure the energy density $E$, the energy flux $q$ and the anisotropic stress $P$, where
\[
E=T^{00},\qquad q^i=T^{0i},\qquad P^{ij}=T^{ij}-\tfrac13Eh^{ij} .
\]
Lengths such as $|q|$ and $|P|$ are taken with respect to $h$. Let $J=\sqrt{\det h}$ and
\[
V(t)=\int_{\T}J\,dx,\qquad a(t)=V(t)^{1/3},\qquad \avg f=\frac1V\int_{\T}fJ\,dx .
\]
Let $\kappa\ge0$. We call $(h,\rho,T)$ a \emph{solution} with the constants $G$, $s$ and $\kappa$ if all this holds and
\begin{equation}\label{eq:adm}
E\ge0\ \text{ on }[0,1]\times\T,\qquad E_*:=\avg E(1/2)>0,\qquad\text{and}\quad |P|\le\kappa E\ \text{ on }[0,1]\times\T\ \text{ if }s>0 .
\end{equation}
The anisotropy of the radiation is measured by
\begin{equation}\label{eq:d}
\eps=\frac{\st q+\st P}{E_*},\qquad \st f^2=\frac1{V(1/2)}\int_0^1\!\!\int_{\T}|f|^2J\,dx\,dt .
\end{equation}
It does not change if $T$ is multiplied by a positive constant.

The tensor $B^i{}_j=\frac12h^{ik}\partial_th_{kj}$ describes the expansion of the dust. Let $\theta=\tr B$ be the expansion rate and $\sigma=B-\frac\theta3I$ the shear. The \emph{backreaction} is
\begin{equation}\label{eq:Q}
Q=\tfrac23\avg{(\theta-\avg\theta)^2}-\avg{|\sigma|^2}.
\end{equation}
For $0<t<1$ it satisfies the averaged equation
\begin{equation}\label{eq:buchert}
3\,\frac{a''}a=Q-4\pi G\avg\rho-s\avg E .
\end{equation}
This equation is known. For dust alone it is due to Buchert~\cite[(10a), (10c)]{Buc00}, who also treated perfect fluids~\cite[(13a)]{Buc01}. R\"as\"anen~\cite[(3.7)]{Ras10} has it for general matter, which includes the case $s=8\pi G$; see also~\cite{BMR20}. We recall the short proof in Section~\ref{sec:identities}.

Finally, we say that $D$ is a Poincar\'e constant of the slice $t=1/2$ if
\begin{equation}\label{eq:poincare}
\Var f\le D^2\,\avg{|\nabla f|^2}\qquad\text{for all smooth functions $f$ on }\T ,
\end{equation}
where $\Var f=\avg{(f-\avg f)^2}$ and all averages and lengths are those of the slice $t=1/2$. The best constant is $\lambda_1^{-1/2}$, where $\lambda_1$ is the first positive eigenvalue of $-\Delta$ on this slice. Here $\Delta$ is the divergence of the gradient. We call $\lambda_1$ the first positive Laplace eigenvalue of the slice.

\subsection*{Results}
A \emph{cutoff} is a smooth function $\chi\ge0$ on $\R$ whose support is a compact subset of $(0,1)$.

\begin{theorem}\label{thm:main}
Let $\chi$ be a cutoff and $\kappa\ge0$. There is a constant $K>0$, which depends only on $\chi$ and $\kappa$, such that
\[
\int_0^1\chi\,Q\,dt\le K\,(D\eps)^{2/5}\qquad\text{and}\qquad 3\int_0^1\chi\,\frac{a''}a\,dt\le K\,(D\eps)^{2/5}
\]
for all $G>0$ and $s\ge0$, every solution $(h,\rho,T)$ with the constants $G$, $s$, $\kappa$, and every Poincar\'e constant $D\ge1$ of the slice $t=1/2$.
\end{theorem}

Since $\rho\ge0$ and $E\ge0$, \eqref{eq:buchert} gives $3\int\chi\,a''/a\,dt\le\int\chi\,Q\,dt$. So the second bound follows from the first one. Neither $\eps$ nor $D\eps$ has to be small.

\begin{theorem}\label{thm:gap}
Let $\chi$ be a cutoff, $\kappa\ge0$ and $\eta_0>0$. There is a constant $K'>0$, which depends only on $\chi$, $\kappa$ and $\eta_0$, with the following properties for all $G>0$ and $s\ge0$ and every solution $(h,\rho,T)$ with the constants $G$, $s$, $\kappa$. Suppose that
\[
\int_0^1\chi\,Q\,dt\ge\eta_0\qquad\text{or}\qquad3\int_0^1\chi\,\frac{a''}a\,dt\ge\eta_0 .
\]
\begin{enumerate}
\item[(a)] Every Poincar\'e constant $D\ge1$ of the slice $t=1/2$ satisfies $D^{-2}\le K'\eps^2$.
\item[(b)] For every $\lambda$ with $K'\eps^2<\lambda\le1$ there is a smooth function $f$ on $\T$ with $\Var f>0$ and $\avg{|\nabla f|^2}<\lambda\Var f$ on the slice $t=1/2$.
\end{enumerate}
\end{theorem}

In other words, $\lambda_1\le K'\eps^2$ if the right side is less than $1$. Theorem~\ref{thm:gap} follows from Theorem~\ref{thm:main} in a few lines. So does the next theorem. Its part~(b) uses the Poincar\'e constant of metrics that are comparable with a flat one.

\begin{theorem}\label{thm:no}
Let $\kappa\ge0$, $\alpha>0$ and $0\le t_0<t_1\le1$.
\begin{enumerate}
\item[(a)] There is no sequence of solutions $(h_n,\rho_n,T_n)$ with constants $G_n>0$, $s_n\ge0$ and $\kappa$, and with Poincar\'e constants $D_n\ge1$ of their slices $t=1/2$, such that $D_n\eps_n\to0$ and $a_n''/a_n\ge\alpha$ on $(t_0,t_1)$ for every $n$.
\item[(b)] Let $c_0>0$ and $c_1\in\R$. There is no sequence of solutions $(h_n,\rho_n,T_n)$ with constants $G_n>0$, $s_n\ge0$ and $\kappa$ such that
\begin{enumerate}
\item[(i)] $c_0|v|^2\le (h_n)_{ij}v^iv^j\le c_1|v|^2$ for all $n$, all $(t,x)\in[0,1]\times\T$ and $v\in\R^3$, where $|v|$ is the Euclidean length,
\item[(ii)] $\eps_n\to0$, and
\item[(iii)] for every $n$ and every $t\in(t_0,t_1)$ we have $a_n''/a_n\ge\alpha$ or $a_n''\ge\alpha$.
\end{enumerate}
\end{enumerate}
\end{theorem}

In~(a) the Poincar\'e constants may tend to infinity, as long as the anisotropy tends to zero faster.

\subsection*{The temperature of the radiation}
The question was about light that is almost equally warm in all directions. The step from there to $\eps$ is standard and is not part of the Lean proof. The energy-momentum tensor of collisionless radiation satisfies~\eqref{eq:radiation}. Suppose that at each event a dust observer sees radiation with the temperature $\Theta(n)>0$ in the direction of the unit vector $n$. We write a bar for the mean over the directions and choose the unit of energy such that $E=\overline{\Theta^4}$. Suppose that $|\Theta-\overline\Theta|\le\nu\,\overline\Theta$ at every event, with $\nu\le1$. Then
\[
q=\overline{\Theta^4n}=\overline{(\Theta^4-\overline\Theta{}^4)\,n},\qquad P=\overline{\Theta^4(n\otimes n-\tfrac13h^{-1})}=\overline{(\Theta^4-\overline\Theta{}^4)(n\otimes n-\tfrac13h^{-1})},
\]
up to the sign of $q$, because $n$ and $n\otimes n-\frac13h^{-1}$ have mean zero. Since $(1+\nu)^4-1\le15\,\nu$, we have $|\Theta^4-\overline\Theta{}^4|\le15\,\nu\,\overline\Theta{}^4$, and $\overline\Theta{}^4\le E$ by Jensen's inequality. Moreover $|n\otimes n-\frac13h^{-1}|=\sqrt{2/3}$. So $|q|$ and $|P|$ are at most $15\,\nu E$, and
\[
\eps\le30\,\nu\,\frac{\st E}{E_*} .
\]
So the theorems apply to sequences with $\nu\to0$ for which the quotient on the right is bounded. For example, let $\overline\Theta\le\Theta_+$ on the whole slab, and let the mean of $\overline\Theta{}^4$ over the slice $t=1/2$ be at least $\Theta_-^4>0$. Then $|q|$ and $|P|$ are at most $15\,\nu\Theta_+^4$ and $E_*\ge\Theta_-^4$. By Lemma~\ref{lem:bounds}, $J^{1/3}$ is a positive concave function of $t\in[0,1]$. So its value at $1/2$ is at least half of its value at any $t$. This gives $V(t)\le8V(1/2)$ and $\eps\le30\sqrt8\,(\Theta_+/\Theta_-)^4\,\nu$. No lower bound on the temperature at other times is needed.

The formula for $P$ also shows that $|P|\le\sqrt{2/3}\,E$ for photons with any distribution over the directions, because $P$ is a mean of tensors of length $\sqrt{2/3}$ with weights whose mean is $E$.

\subsection*{Explicit solutions}
The next proposition shows that the hypotheses can be met by dust and radiation that both gravitate.

\begin{proposition}\label{prop:examples}
There are constants $A>0$, $D\ge1$, $c_0>0$ and $c_1$ such that the following holds for all $G>0$, $s>0$ and $\delta\in[0,\frac14]$. Let $r=1+t$ and
\begin{align*}
h&=\diag\bigl(r\,e^{8\delta r^{1/4}},\,r\,e^{-8\delta r^{1/4}},\,r\bigr),&\rho&=\frac{\delta^2}{4\pi G\,r^{3/2}},\\
E&=\frac1s\Bigl(\frac3{4r^2}-\frac{3\delta^2}{r^{3/2}}\Bigr),\qquad q=0,&P^i{}_j&=\frac{3\delta}{4s\,r^{7/4}}\diag(1,-1,0).
\end{align*}
This is a solution with the constants $G$, $s$ and $\kappa=\sqrt{2/3}$. It satisfies the inequalities in Theorem~\ref{thm:no}{\rm(b)(i)}, has the Poincar\'e constant $D$, and $\eps\le A\delta$. If $\delta>0$, then $\rho>0$ everywhere and $\eps>0$.
\end{proposition}

In fact $\eps=3\cdot24^{1/4}\,\delta/(4-8\sqrt6\,\delta^2)$, as we show in Section~\ref{sec:examples}. These universes are homogeneous, and their backreaction is $Q=-2\delta^2r^{-3/2}\le0$. For $\delta=0$ the flux and the anisotropic stress vanish. This does not say that the radiation is isotropic, because a conserved tensor does not determine the distribution of the radiation over the directions. We do not claim that these tensors come from solutions of the collisionless Boltzmann equation.

\subsection*{Limits of the result}
The theorems concern averages over all of space and over a time interval, and they use what every dust observer sees at all times $0\le t\le1$. They say nothing about what one observer measures, about distances to supernovae, or about a single microwave sky. So they do not settle whether uneven expansion explains the observed acceleration. Space is a three-torus, the dust has no rotation and no pressure, the cosmological constant is zero, the solution is smooth up to both end times, and the radiation exchanges no energy or momentum with the dust. The bound is one-sided: the backreaction may be very negative, the shear need not be small, and we do not show that anything approaches a homogeneous and isotropic universe. We do not know whether positive average backreaction occurs in this class while $\eps\to0$ and $D\eps$ stays bounded below. Proposition~\ref{prop:examples} only shows that the hypotheses can be met. We do not claim that the exponents are the best ones, and we have not computed the constants $K$ and $K'$.

\subsection*{Relation to earlier work}
\emph{Maeda's theorem.} The result closest in content is Theorem~A of Maeda~\cite{Mae26a}. It concerns globally hyperbolic spacetimes with a compact Cauchy surface $\Sigma$ and the strong energy condition, and light that starts isotropically with one temperature on $\Sigma$. Part~(ii) says that on the slices of equal age the cube root of the volume is a concave function of the age, up to explicit errors. The errors are bounded in terms of two numbers: the largest discrepancy between the clocks that the temperature defines along the world lines, and the tilt between the freely falling observers and the frame in which the light has no dipole. Part~(i) and Proposition~A1.1 give a sufficient condition for small errors. It is enough that every freely falling observer who starts orthogonally to $\Sigma$ sees this light equally warm in all directions, up to a factor $e^{\pm\nu}$, and that $\nu$ times the sum of the largest diameter of the slices and the length of the time window is small up to a logarithmic factor, where lengths and times are multiplied by the temperature. Nothing is assumed about derivatives of the temperature. Here we bound a signed integral of the backreaction directly by two moments of the radiation in space-time $L^2$ and the Poincar\'e constant of one slice. Our assumptions on the matter, the slices and the topology are more special. Theorem~\ref{thm:no}(b) is related to Maeda's theorem, since comparable metrics have bounded diameter. In another paper, Maeda~\cite{Mae27} shows that exactly uniform skies for all dust on a piece of our light cone force a homogeneous and isotropic metric there, and explains why nearly uniform skies do not give a nearly uniform universe without a further hypothesis.

\emph{Bounds with derivatives.} Maartens, Ellis and Stoeger~\cite{MES95} consider dust and collisionless radiation that both gravitate. They assume that the multipoles of the temperature are small at every point and that their derivatives are small too. To first order in these quantities, their estimate~\cite[(62)]{MES95} bounds $|\nabla\theta|/\theta$ by the Hubble rate times a combination of their bounds for the dipole and the quadrupole, with coefficients that contain the density parameters. Let $\eps_{\mathrm{pt}}$ be a bound for the multipoles at every point, and suppose that an estimate $|\nabla\theta|\le C\eps_{\mathrm{pt}}$ holds on the support of $\chi$. The slices at these times are comparable with the slice $t=1/2$ by Lemma~\ref{lem:bounds}. So Poincar\'e's inequality gives $Q\le\frac23\Var\theta\le C'D^2\eps_{\mathrm{pt}}^2$, where $D$ is a Poincar\'e constant of the slice $t=1/2$. In a few lines this leads to the analog $D^{-2}\le C''\eps_{\mathrm{pt}}^2$ of Theorem~\ref{thm:gap}, and the power $2$ of $D\eps_{\mathrm{pt}}$ is better than our $2/5$. What is added here is that no bound on any derivative is needed, and that only two moments have to be small, in $L^2$ and not at every point.

\emph{The square.} Our proof starts from an exact expression for $Q$ as minus a square minus a curvature term. Goel~\cite[Theorems~1 and~2]{Goe26} and Maeda~\cite[(5.3)]{Mae26b} found identities of a similar kind for dust, which give $Q\le0$ if the Ricci curvature of the slice is nonnegative. Goel also bounds $Q$ in terms of a lower bound for the Ricci curvature and $\lambda_1$~\cite[Theorem~3]{Goe26}, and treats slices with a momentum density~\cite[Theorem~7]{Goe26}, which corresponds to our energy flux for $s>0$. Inequalities of this kind are known in geometry as almost-Schur lemmas~\cite{DLT12,Che14}. In particular, Cheng's theorem~\cite[Theorem~1.7]{Che14}, applied to $B$ for $s=0$, gives $Q\le(3c/\lambda_1)\avg{|\sigma|^2}$ if $\Ric\ge-2c$ on the slice with $c\ge0$. These results concern one slice, need information on the curvature, and do not involve the conservation laws of radiation. Goel~\cite[Theorem~5]{Goe26} and Maeda~\cite[Appendix~A.2]{Mae26b} also give examples of dust on connected compact slices in which $a$ accelerates for some time.

\emph{Integration in time.} D'Ambrosio~\cite{DAm26} bounds $\theta$ on every world line by the lifetime of the dust and integrates Bochner's formula over time, so that no bound on the curvature is needed. We use both ideas. The results in~\cite{DAm26} assume that the space-time integral of $|\sigma|^2$ tends to zero. We do not assume this.

\emph{Shear.} Nearly isotropic light does not force small shear. In the solutions studied by Lee, Nungesser and Stalker~\cite{LNS22} the shear in units of the expansion rate stays small but does not tend to zero, and the Weyl curvature in the same units is unbounded. Newton~\cite{New26,New26b} describes solutions on $\T$ with dust and collisionless radiation that both gravitate. Their temperature converges uniformly to a homogeneous one while the mean squared shear stays bounded below. On the role of derivatives see also R\"as\"anen~\cite{Ras09}. A bound on the average expansion rate, for weak gravitational fields and with no bound on the density, is in~\cite{Ozo26}.

\subsection*{Idea of the proof}
Suppose that $q$ and $P$ are small. The conservation of momentum then says that the gradient of the pressure $E/3$ is small in a weak sense. So the deviation of $E$ from its mean over the slice is small in a weak sense too: when it is tested against functions of space and time that are bounded in $L^2$ together with one time derivative. It need not be small on every slice, but it becomes small in $L^2$ if we smooth it over a short time $\tau$. The conservation of energy says that $E$ changes at the rate $-\frac43\theta E$, up to the divergence of $q$ and a small term. So after smoothing, $\theta$ must be nearly constant in space too, up to the divergence of $q$.

For every function $z$ on a slice, $Q$ is at most the mean of $\frac23(\theta-\avg\theta-\Delta z)^2$ minus the mean of $\Ric(\nabla z,\nabla z)$, plus a harmless term if the radiation gravitates. We choose $z$ such that $\Delta z$ is only the part of $\theta-\avg\theta$ that comes from the smoothed divergence of $q$. Then $\nabla z$ is as small as $q$, and no factor $D$ is lost. All other parts stay in the square. We have no bound on the curvature. But the evolution equation for $h$ expresses $\Ric$ through the matter and the time derivative of $B$. So after multiplication with a cutoff in time we can integrate by parts, and only $|B|^2$ and the matter remain. By Raychaudhuri's equation their time integral along each world line is bounded, because the world lines exist for a fixed time before and after.

To estimate the square we test the deviation of $E$ from its mean against a function $\Phi$ of space and time. This costs a factor $D$ and one time derivative of $\Phi$. The smoothing pays for the derivative: after smoothing, the time derivative of the deviation has size $D\eps/\tau^2$ in $L^2$.

The exponents come from two lines. With $x=D\eps$ the error of the smoothing contributes $\tau$ and the deviation of $E$ contributes $x^2/\tau^4$, up to constants. They are equal for $\tau=x^{2/5}$, which gives Theorem~\ref{thm:main}. If the left side is at least $\eta_0$, then $(D\eps)^2\ge(\eta_0/K)^5$, which gives $D^{-2}\le(K/\eta_0)^5\eps^2$.

\section{Identities}\label{sec:identities}

In this section $0<t<1$, and $(h,\rho,T)$ is a solution with the constants $G$, $s$ and $\kappa$. Dots are derivatives in $t$, and $\nabla$, $\Delta$ and $\Ric$ belong to the metric $h(t,\cdot)$ on $\T$. We raise and lower spatial indices with $h$. The tensors $B$, $\sigma$, $P$, $\Ric$ and Hessians are written with mixed indices, such as $P^i{}_j=P^{ik}h_{kj}$. They are self-adjoint with respect to $h$. For such tensors let
\[
M:N=M^i{}_jN^j{}_i,\qquad |M|^2=M:M,\qquad M(\xi,\zeta)=M^i{}_jh^{jk}\xi_k\zeta_i
\]
for covectors $\xi$, $\zeta$. Then $|M:N|\le|M||N|$ and $|M(\xi,\zeta)|\le|M||\xi||\zeta|$. Let
\[
w=\frac J{V(1/2)},\qquad W=\int_{\T}w\,dx=\frac{V(t)}{V(1/2)},\qquad\text{so that}\qquad \avg f=\frac1W\int fw\,dx .
\]
All integrals over $x$ are over $\T$. Since $w$ is a constant multiple of $J$, we have $\int w\,\nabla_iY^i\,dx=\int\partial_i(wY^i)\,dx=0$ for every smooth vector field $Y$.

\subsection*{The dust}
The Christoffel symbols of~\eqref{eq:metric} with at least one index $0$ are
\[
\Gamma^0_{ij}=h_{ik}B^k{}_j,\qquad \Gamma^i_{0j}=\Gamma^i_{j0}=B^i{}_j ,
\]
and the others are zero. The $\Gamma^k_{ij}$ are those of $h$. Inserting this into the definition of the Ricci tensor and using $\dot h_{ij}=2h_{ik}B^k{}_j$, we get
\[
R_{00}=-\dot\theta-|B|^2,\qquad R_{0i}=\nabla_jB^j{}_i-\partial_i\theta,\qquad R_{ij}=\Ric_{ij}+h_{ik}\bigl(\dot B+\theta B\bigr){}^k{}_j .
\]
Since $T_{00}=E$, $T_{0i}=-q_i$ and $T_{ij}=\frac13Eh_{ij}+P_{ij}$, the right sides of~\eqref{eq:einstein} are $4\pi G\rho+sE$, $-sq_i$ and $(4\pi G\rho+\frac s3E)h_{ij}+sP_{ij}$. So we have
\begin{align}
\dot w&=\theta w,\label{eq:vol}\\
-\dot\theta&=\beta,\qquad \beta:=|B|^2+4\pi G\rho+sE\ge|B|^2,\label{eq:ray}\\
\nabla_jB^j{}_i&=\partial_i\theta-s\,q_i,\label{eq:mom}\\
\Ric&=\bigl(4\pi G\rho+\tfrac s3E\bigr)I+sP-\dot B-\theta B .\label{eq:evol}
\end{align}
Equation~\eqref{eq:ray} is Raychaudhuri's equation.

\emph{The averaged equation.} We have $V'=\int\theta J\,dx$ and $V''=\int(\dot\theta+\theta^2)J\,dx$. With $a=V^{1/3}$ and $|B|^2=|\sigma|^2+\frac13\theta^2$ we get
\[
3\,\frac{a''}a=\frac{V''}V-\frac23\Bigl(\frac{V'}V\Bigr)^2=\avg{\dot\theta+\theta^2}-\tfrac23\avg\theta^2=\tfrac23\bigl(\avg{\theta^2}-\avg\theta^2\bigr)-\avg{|\sigma|^2}-4\pi G\avg\rho-s\avg E ,
\]
which is~\eqref{eq:buchert}.

\subsection*{The radiation}
We have $T^{0}{}_i=q_i$, $T^j{}_i=\frac13E\delta^j_i+P^j{}_i$ and $\tr P=0$. The time component and the spatial components of $\nabla_bT^{ab}=0$, the latter with the index lowered, are
\begin{align}
\partial_t(wE)+\partial_i(wq^i)+w\bigl(\tfrac13\theta E+B:P\bigr)&=0,\label{eq:energy}\\
\partial_t(wq_i)+w\,\nabla_jT^j{}_i&=0.\label{eq:flux}
\end{align}
In the second equation the two terms with $B$ and $q$ cancel: for a symmetric tensor, $J\nabla_bT^b{}_i=\partial_b(JT^b{}_i)-J\Gamma^c_{ib}T^b{}_c$, and the terms with an index $0$ in the last sum are $\Gamma^0_{ij}T^j{}_0+\Gamma^j_{i0}T^0{}_j=-B^j{}_iq_j+B^j{}_iq_j=0$.

Let $z$ be a smooth function of $(t,x)$. We write $dz$ for its spatial differential, with components $z_i=\partial_iz$, and $\nabla^2z$ for its Hessian. By~\eqref{eq:flux}, $\partial_th^{ij}=-2B^i{}_kh^{kj}$ and an integration by parts,
\begin{equation}\label{eq:momtest}
\frac{d}{dt}\int wq^iz_i\,dx=\int w\Bigl(\tfrac13E\,\Delta z+P:\nabla^2z-2B^i{}_jq^jz_i+q^i\dot z_i\Bigr)dx .
\end{equation}

\emph{The case $\eps=0$.} In this case the claim of Theorem~\ref{thm:main} is known and holds at each time. If $q=0$ and $P=0$, then~\eqref{eq:flux} gives $\partial_iE=0$, and~\eqref{eq:energy} with~\eqref{eq:vol} gives $\dot E=-\frac43\theta E$. Since $E=E_*>0$ at $t=1/2$, this linear equation shows that $E>0$ at all times. So $\theta$ depends only on $t$, and $Q=-\avg{|\sigma|^2}\le0$. This argument is part of the proof of the theorem of Ehlers, Geren and Sachs; compare~\cite[(3)--(10)]{CM10}.

\subsection*{The square}
For every smooth function $z$ on a slice, Bochner's formula in integrated form is
\begin{equation}\label{eq:bochner}
\int w\bigl(|\nabla^2z|^2-(\Delta z)^2+\Ric(dz,dz)\bigr)dx=0 .
\end{equation}
It follows from $\nabla_i(z^j\nabla_jz^i-z^i\Delta z)=|\nabla^2z|^2-(\Delta z)^2+\Ric(dz,dz)$, where $z^i=h^{ij}z_j$.

\begin{lemma}\label{lem:square}
Let $\vt=\theta-\avg\theta$, and let $(\nabla^2z)^\circ=\nabla^2z-\frac13(\Delta z)I$ be the trace-free part of the Hessian. For every smooth function $z$ on a slice,
\begin{multline}\label{eq:square}
W\,Q=\frac23\int w(\vt-\Delta z)^2dx-\int w\Ric(dz,dz)\,dx\\
-2s\int w\,q^iz_i\,dx-\int w\bigl|\sigma-(\nabla^2z)^\circ\bigr|^2dx .
\end{multline}
\end{lemma}

\begin{proof}
By~\eqref{eq:mom}, $\int wB:\nabla^2z\,dx=-\int w\,z^i(\partial_i\theta-sq_i)\,dx=\int w(\theta\Delta z+s\,q^iz_i)\,dx$. Since $\int w\Delta z\,dx=0$, this gives $\int w\,\sigma:\nabla^2z\,dx=\int w(\frac23\vt\Delta z+s\,q^iz_i)\,dx$. With~\eqref{eq:bochner} the last integral in~\eqref{eq:square} is therefore
\begin{multline*}
\int w\Bigl(|\sigma|^2-2\sigma:\nabla^2z+|\nabla^2z|^2-\tfrac13(\Delta z)^2\Bigr)dx\\
=\int w\Bigl(|\sigma|^2-\tfrac43\vt\Delta z-2s\,q^iz_i+\tfrac23(\Delta z)^2-\Ric(dz,dz)\Bigr)dx .
\end{multline*}
So the right side of~\eqref{eq:square} is $\int w(\frac23\vt^2-|\sigma|^2)\,dx=W\,Q$.
\end{proof}

If $s=0$ and $\Delta z=\vt$, this is Maeda's identity~\cite[(5.3)]{Mae26b}; see also~\cite[Theorem~1]{Goe26}.

\section{Uniform bounds and potentials}\label{sec:bounds}

\subsection*{Normalization}
From now on we fix a cutoff $\chi$ and $\kappa\ge0$, and consider a solution with constants $G$, $s$, $\kappa$ and a Poincar\'e constant $D\ge1$ of the slice $t=1/2$. We replace $T$ by $T/E_*$, and $E$, $q$, $P$ now denote the components of this tensor. It satisfies~\eqref{eq:radiation}, and~\eqref{eq:einstein} holds with
\[
\gamma=s\,E_*
\]
in place of $s$. So all identities of Section~\ref{sec:identities} hold with $\gamma$ in place of $s$. In particular $\beta=|B|^2+4\pi G\rho+\gamma E$. Moreover, $E\ge0$, and $|P|\le\kappa E$ if $\gamma>0$. Neither $Q$ nor $\eps$ has changed, and we have
\begin{equation}\label{eq:normal}
\avg E(1/2)=1,\qquad \st q+\st P=\eps .
\end{equation}

We write $X\lesssim Y$ if $X\le\mathrm{const}\cdot Y$ with a constant that depends only on $\chi$ and $\kappa$. In particular it does not depend on $G$, $s$, $h$, $\rho$, $T$, $\eps$, $D$ or the smoothing time $\tau$ below.

Choose $\eta\in(0,\frac1{12}]$, depending only on $\chi$, such that the support of $\chi$ is contained in $[5\eta,1-5\eta]$. Let
\[
I_j=[(j+1)\eta,\,1-(j+1)\eta],\qquad j=0,\dots,4 .
\]
Then $I_0\supset I_1\supset\dots\supset I_4\supset\operatorname{supp}\chi$, and all these intervals contain $1/2$. Whenever we use a cutoff between two of these intervals, it is chosen once for given $\eta$, so that its derivatives are $\lesssim1$.

\subsection*{A fixed measure}
Let $w_*=w(1/2,\cdot)$. Then $\int w_*\,dx=1$, so $\mu=w_*\,dx$ is a probability measure on $\T$ that does not depend on $t$. Let
\[
m=\frac w{w_*},\qquad\text{so that}\qquad \int fw\,dx=\int fm\,d\mu .
\]
For functions, vector fields, covector fields and mixed tensors $f$ on the slice $t$ and for an interval $I\subset[0,1]$ let
\[
\norm{f(t)}^2=\int|f(t,x)|^2\,d\mu(x),\qquad \norm f_I^2=\int_I\norm{f(t)}^2\,dt .
\]
Here the length $|f|$ is taken with respect to $h(t,x)$. For functions, $\norm{f(t)}$ does not involve the metric at the time $t$. For a covector field $\xi$ on $\T$ let $\norm\xi_*$ be the norm with the lengths of $h(1/2,\cdot)$.

\begin{lemma}\label{lem:bounds}
For each $x$, $J^{1/3}$ is a concave function of $t$. With $M=3/\eta$ we have, for all $x$,
\[
|\theta|\le M\ \text{ on }I_0,\qquad \int_{I_0}\beta\,dt\le2M .
\]
There is a constant $\Lambda\lesssim1$ such that for all $t,t'\in I_0$, all $x$ and every covector $\xi$,
\[
\Lambda^{-1}\le m\le\Lambda,\qquad \Lambda^{-1}\le W\le\Lambda,\qquad |\xi|^2_{h(t,x)}\le\Lambda\,|\xi|^2_{h(t',x)} .
\]
Moreover, $\norm B_{I_0}^2\le2M$ and $\norm q_{I_0}+\norm P_{I_0}\lesssim\eps$.
\end{lemma}

\begin{proof}
Fix $x$ and let $l(t)=J(t,x)^{1/3}>0$. By~\eqref{eq:vol} and~\eqref{eq:ray}, $\dot l=\frac13\theta l$ and
\[
\ddot l=\tfrac13l\bigl(\dot\theta+\tfrac13\theta^2\bigr)=-\tfrac13l\bigl(|\sigma|^2+4\pi G\rho+\gamma E\bigr)\le0 .
\]
So $l$ is concave, and it lies below its tangent at $t$. At the times $0$ and $1$ this gives $0\le l(t)-t\,\dot l(t)$ and $0\le l(t)+(1-t)\,\dot l(t)$, that is,
\[
-\frac3{1-t}\le\theta\le\frac3t .
\]
This proves the bound for $|\theta|$ on $I_0$, and the integral of $\beta=-\dot\theta$ is a difference of two values of $\theta$. Next, $|\partial_t\log m|=|\theta|\le M$ and $m=1$ at $t=1/2$. Since $\partial_t|\xi|^2=-2B(\xi,\xi)$ and $|B|^2\le\beta$,
\[
\bigl|\partial_t\log|\xi|^2\bigr|\le2|B|,\qquad \int_{I_0}2|B|\,dt\le2\Bigl(\int_{I_0}|B|^2dt\Bigr)^{1/2}\le2(2M)^{1/2} .
\]
So $\Lambda=\exp(M+2(2M)^{1/2})$ has the required properties; the bounds for $W=\int m\,d\mu$ follow from those for $m$. Since $\mu$ is a probability measure, $\norm B_{I_0}^2\le\int\!\int_{I_0}\beta\,dt\,d\mu\le2M$. The last claim follows from~\eqref{eq:normal} and $\int_{I_0}\int|q|^2\,d\mu\,dt\le\Lambda\int_{I_0}\int|q|^2w\,dx\,dt\le\Lambda\st q^2$, and in the same way for $P$.
\end{proof}

The upper bound for $\theta$ is known~\cite[(13)]{Ras06}, and for dust both bounds are in~\cite[Section~2.1]{DAm26}. By the lemma, $|\avg f|\lesssim\int|f|\,d\mu\le\norm{f(t)}$ for functions $f$ and $t\in I_0$. We use this often.

\subsection*{A dual norm}
For a smooth function $F$ on $\T$ with $\int F\,d\mu=0$ let
\[
\dual F=\sup\Bigl\{\int F\varphi\,d\mu:\ \varphi\in C^\infty(\T),\ \norm{d\varphi}_*\le1\Bigr\}.
\]
This norm does not depend on $t$. Since $\int F\,d\mu=0$, it is enough to consider functions $\varphi$ with $\int\varphi\,d\mu=0$. For these, \eqref{eq:poincare} gives
\begin{equation}\label{eq:phi}
\norm\varphi\le D\norm{d\varphi}_* .
\end{equation}

\begin{lemma}\label{lem:dual}
Let $t\in I_0$. For all smooth functions $f$, $\varphi$ and $F$ with $\int F\,d\mu=0$ and all smooth vector fields $Y$ on $\T$,
\[
\dual{m(f-\avg f)}\lesssim D\norm f,\qquad \dual{w_*^{-1}\partial_i(wY^i)}\lesssim\norm{Y(t)},\qquad \Bigl|\int F\varphi\,d\mu\Bigr|\lesssim\dual F\norm{d\varphi(t)} ,
\]
where the lengths of $Y$ and $d\varphi$ are taken with respect to $h(t,\cdot)$.
\end{lemma}

\begin{proof}
The functions on the left have integral zero with respect to $\mu$. By Lemma~\ref{lem:bounds}, $\norm{d\varphi(t)}$ and $\norm{d\varphi}_*$ are comparable. If $\varphi$ satisfies~\eqref{eq:phi}, then
\[
\int m(f-\avg f)\varphi\,d\mu\lesssim\norm{f-\avg f}\norm\varphi\lesssim\norm f\,D\norm{d\varphi}_* .
\]
Moreover $\int w_*^{-1}\partial_i(wY^i)\varphi\,d\mu=-\int wY^i\partial_i\varphi\,dx=-\int mY^i\partial_i\varphi\,d\mu\lesssim\norm{Y(t)}\norm{d\varphi}_*$. The last inequality follows from the definition and the comparison of $\norm{d\varphi}_*$ with $\norm{d\varphi(t)}$.
\end{proof}

\subsection*{Potentials}
Let $F$ be a smooth function on $I'\times\T$, where $I'\subset I_0$ is a closed interval, and suppose that $\int F(t,x)\,d\mu=0$ for all $t\in I'$. For each $t$ let $z(t,\cdot)$ be the solution of
\begin{equation}\label{eq:potential}
\partial_i\bigl(wh^{ij}\partial_jz\bigr)=w_*F,\qquad \int z\,dx=0 ,
\end{equation}
that is, $m\Delta z=F$. We call $z$ the \emph{potential} of $F$. It exists, is unique and is smooth in $(t,x)$. Indeed, for each $t$ the operator in~\eqref{eq:potential} is symmetric and elliptic with smooth coefficients, and its kernel consists of the constants. By the Lax--Milgram theorem and elliptic regularity (see~\cite{GT01}) it is an isomorphism between the spaces of functions with mean zero in the Sobolev spaces $H^{k+2}(\T)$ and $H^k(\T)$, for every $k\ge0$. As a bounded operator it depends smoothly on $t$. So its inverse does too, and $z$ is a smooth function of $t$ with values in every $H^k(\T)$.

\begin{lemma}\label{lem:potential}
Let $(I',I)$ be $(I_0,I_1)$ or $(I_3,I_4)$. Let $F$ and $z$ be as above, and let
\[
\GG^2=\int_{I'}\dual F^2\,dt,\qquad \HH^2=\int_{I'}\dual{\dot F}^2\,dt .
\]
Then $\norm{dz(t)}\lesssim\dual{F(t)}$ for $t\in I'$,
\begin{equation}\label{eq:X}
\int_I\!\int\beta\,|dz|^2\,d\mu\,dt\lesssim\GG^2+\GG\HH,\qquad \norm{d\dot z}_I^2\lesssim\GG^2+\HH^2 ,
\end{equation}
and for every smooth function $\psi$ of $t$ with support in $I$,
\begin{equation}\label{eq:ricci}
\Bigl|\int\psi\int m\Ric(dz,dz)\,d\mu\,dt\Bigr|\lesssim\bigl(\sup|\psi|+\sup|\psi'|\bigr)\bigl(\GG^2+\GG^{1/2}\HH^{3/2}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
We multiply~\eqref{eq:potential} by $z$ and integrate. Lemma~\ref{lem:dual} gives $\int m|dz|^2\,d\mu=-\int Fz\,d\mu\lesssim\dual F\norm{dz(t)}$, which is the first claim.

\emph{The derivative $\dot z$.} We have $\partial_t(wh^{ij})=w(\theta h^{ij}-2B^i{}_kh^{kj})$ and $|\theta|\le\sqrt3\,|B|$. Since $w_*$ and $\mu$ do not depend on $t$, $\int\dot F\,d\mu=0$. We differentiate~\eqref{eq:potential} in $t$, multiply by $\dot z$ and integrate:
\[
\int m|d\dot z|^2\,d\mu=-\int\dot F\dot z\,d\mu-\int m\bigl(\theta\,h^{ij}z_j\dot z_i-2B(dz,d\dot z)\bigr)d\mu\lesssim\Bigl(\dual{\dot F}+\bigl\lVert|B|\,dz\bigr\rVert\Bigr)\norm{d\dot z} .
\]
Let $\zeta$ be a cutoff with $\zeta=1$ on $I$, $0\le\zeta\le1$ and support in the interior of $I'$. Let
\[
X^2=\int\zeta^2\!\int\beta\,|dz|^2m\,d\mu\,dt,\qquad Z^2=\int\zeta^2\norm{d\dot z}^2\,dt .
\]
Since $|B|^2\le\beta$, we have shown that
\begin{equation}\label{eq:Z}
Z\lesssim\HH+X .
\end{equation}

\emph{The bound for $X$.} We insert $\beta=-\dot\theta$ and integrate by parts in $t$ for each $x$. With $\dot m=\theta m$,
\begin{align*}
X^2&=\iint\theta\,\partial_t\bigl(\zeta^2|dz|^2m\bigr)d\mu\,dt\\
&=\iint\theta\,m\Bigl(2\zeta\zeta'|dz|^2+\zeta^2\theta|dz|^2-2\zeta^2B(dz,dz)+2\zeta^2h^{ij}z_i\dot z_j\Bigr)d\mu\,dt .
\end{align*}
Here $|\theta|\le M\lesssim1$. By the Cauchy--Schwarz inequality, the first claim and~\eqref{eq:Z},
\[
X^2\lesssim\GG^2+\GG X+\GG Z\lesssim\GG^2+\GG X+\GG\HH .
\]
So $X^2\lesssim\GG^2+\GG\HH$, and~\eqref{eq:Z} gives $Z\lesssim\GG+\HH$. This is~\eqref{eq:X}.

\emph{The curvature term.} By~\eqref{eq:evol},
\[
\Ric(dz,dz)=S-\dot B(dz,dz)-\theta B(dz,dz),\qquad S=\bigl(4\pi G\rho+\tfrac\gamma3E\bigr)|dz|^2+\gamma P(dz,dz) .
\]
Since $|P|\le\kappa E$ if $\gamma>0$, we have $|S|\le(1+\kappa)(4\pi G\rho+\gamma E)|dz|^2\le(1+\kappa)\beta|dz|^2$. For each $x$ we integrate the term with $\dot B$ by parts in $t$. With $z^j=h^{jk}z_k$ and $\dot B(dz,dz)=\dot B^i{}_jz^jz_i$,
\[
-\int\psi m\,\dot B^i{}_jz^jz_i\,dt=\int B^i{}_j\,\partial_t\bigl(\psi mz^jz_i\bigr)dt,\qquad \partial_tz^j=-2B^j{}_kz^k+h^{jk}\dot z_k .
\]
The two terms with $\theta B$ cancel, and we get
\begin{multline*}
\iint\psi m\Ric(dz,dz)\,d\mu\,dt\\
=\iint m\Bigl(\psi S+\psi'B(dz,dz)-2\psi\,B^2(dz,dz)+2\psi\,B(dz,d\dot z)\Bigr)d\mu\,dt ,
\end{multline*}
where $B^2$ is the square of the matrix $B$ and $0\le B^2(dz,dz)\le|B|^2|dz|^2$. Let $N=\sup|\psi|+\sup|\psi'|$. Since $\zeta=1$ on the support of $\psi$, the absolute value of the right side is
\[
\lesssim N\bigl(X^2+X\GG+XZ\bigr)\lesssim N\bigl(X^2+X\GG+X\HH\bigr),\qquad X\lesssim\GG+(\GG\HH)^{1/2} .
\]
If $\HH\le\GG$, then the last bracket is $\lesssim\GG^2$. If $\HH>\GG$, then $X\lesssim(\GG\HH)^{1/2}$ and the bracket is $\lesssim\GG^{1/2}\HH^{3/2}$. This proves~\eqref{eq:ricci}.
\end{proof}

\section{The energy density}\label{sec:energy}

Let
\[
b=\avg E,\qquad e=m(E-b),\qquad \ell=m\vt=m(\theta-\avg\theta),\qquad j=w_*^{-1}\partial_i(wq^i) .
\]
The functions $e$, $\ell$ and $j$ have integral zero with respect to $\mu$.

\begin{lemma}\label{lem:mean}
There are constants $\eps_0\in(0,1]$ and $C\ge1$, which depend only on $\chi$ and $\kappa$, such that $\eps\le\eps_0$ implies
\[
C^{-1}\le b\le C\ \text{ on }I_0\qquad\text{and}\qquad\gamma\le C .
\]
\end{lemma}

\begin{proof}
We integrate~\eqref{eq:energy} over $x$. Since $\int wE\,dx=bW$ and $W'=W\avg\theta$,
\begin{equation}\label{eq:b}
b'=-b\avg\theta-\tfrac13\avg{\theta E}-\avg{B:P} .
\end{equation}
Since $E\ge0$, we have $|\avg{\theta E}|\le Mb$ on $I_0$. So $|b'|\le Ab+v$ with $A=\frac43M$ and $v=\avg{|B||P|}$. By Lemma~\ref{lem:bounds}, $\int_{I_0}v\,dt\lesssim\norm B_{I_0}\norm P_{I_0}\le C_1\eps$ with a constant $C_1\lesssim1$. By~\eqref{eq:normal}, $b(1/2)=1$. For $t\ge\frac12$ in $I_0$ we integrate the inequalities $(b\exp(A(t-\frac12)))'\ge-v\exp(A(t-\frac12))$ and $(b\exp(-A(t-\frac12)))'\le v$ and get
\[
\exp(-A)-C_1\eps\le b(t)\le\exp(A)(1+C_1\eps) .
\]
For $t\le\frac12$ the same holds with the direction of time reversed. This proves the claim for $b$ with $\eps_0=\min(1,\exp(-A)/(2C_1))$. Finally, $\gamma E\le\beta$ gives
\[
\gamma\int_{I_0}bW\,dt=\gamma\int_{I_0}\!\int mE\,d\mu\,dt\le\Lambda\int\!\int_{I_0}\beta\,dt\,d\mu\le2M\Lambda ,
\]
and $bW\gtrsim1$ on $I_0$, whose length is at least $\frac56$. So $\gamma\lesssim1$.
\end{proof}

The next estimate says that $e$ is small when it is tested against functions with a time derivative in $L^2$. It does not need $\eps\le\eps_0$.

\begin{lemma}\label{lem:weak}
Let $\Phi$ be a smooth function on $[0,1]\times\T$ with support in $I_2\times\T$. Then
\[
\Bigl|\iint e\,\Phi\,d\mu\,dt\Bigr|\lesssim D\eps\,\bigl(\norm\Phi_{I_2}+\norm{\dot\Phi}_{I_2}\bigr) .
\]
\end{lemma}

\begin{proof}
Let $A_0=\norm\Phi_{I_2}+\norm{\dot\Phi}_{I_2}$. For a function $f$ let $f^\circ=f-\avg f$. Let $p$ be the potential of $F=m\Phi^\circ$ on $I_0$, so that $\Delta p=\Phi^\circ$. For $t\notin I_2$ we have $F=0$ and $p=0$. By~\eqref{eq:vol}, $\avg\Phi'=\avg{\dot\Phi}+\avg{\theta\Phi}-\avg\theta\avg\Phi=\avg{\dot\Phi}+\avg{\theta\Phi^\circ}$, so
\[
\dot F=m\bigl(\theta\Phi^\circ+\dot\Phi-\avg\Phi'\bigr)=m\bigl((\dot\Phi)^\circ+(\theta\Phi^\circ)^\circ\bigr) .
\]
Since $|\theta|\le M$, Lemma~\ref{lem:dual} gives $\dual F\lesssim D\norm\Phi$ and $\dual{\dot F}\lesssim D(\norm{\dot\Phi}+\norm\Phi)$. So $\GG+\HH\lesssim DA_0$ in Lemma~\ref{lem:potential} for $(I_0,I_1)$. Since $|B|^2\le\beta$, we get
\begin{equation}\label{eq:u}
\norm{dp}_{I_0}+\bigl\lVert|B|\,dp\bigr\rVert_{I_1}+\norm{d\dot p}_{I_1}\lesssim DA_0 .
\end{equation}
Let $\psi_1$ be a cutoff with $\psi_1=1$ on $I_2$ and support in $I_1$. We multiply~\eqref{eq:bochner} for $z=p$ by $\psi_1$ and integrate over $t$. By~\eqref{eq:ricci} and $D\ge1$,
\begin{equation}\label{eq:hess}
\norm{\nabla^2p}_{I_2}^2\lesssim\int\psi_1\int m(\Phi^\circ)^2\,d\mu\,dt+\Bigl|\int\psi_1\int m\Ric(dp,dp)\,d\mu\,dt\Bigr|\lesssim A_0^2+D^2A_0^2\lesssim D^2A_0^2 .
\end{equation}
Now we integrate~\eqref{eq:momtest} for $z=p$ over $t$. There are no boundary terms. Since
\[
\int wE\,\Delta p\,dx=\int mE(\Phi-\avg\Phi)\,d\mu=\int mE\Phi\,d\mu-b\int m\Phi\,d\mu=\int e\,\Phi\,d\mu ,
\]
we get
\[
\frac13\iint e\,\Phi\,d\mu\,dt=-\iint m\Bigl(P:\nabla^2p-2B^i{}_jq^jp_i+q^i\dot p_i\Bigr)d\mu\,dt .
\]
By the Cauchy--Schwarz inequality, \eqref{eq:u}, \eqref{eq:hess} and $\norm q_{I_0}+\norm P_{I_0}\lesssim\eps$, each term on the right is $\lesssim\eps DA_0$.
\end{proof}

\subsection*{The evolution of $e$}
For a function $f$ on the slice $t$ let
\[
\CC f=f-\omega\int f\,d\mu,\qquad \omega=\frac mW .
\]
Then $m(f-\avg f)=\CC(mf)$, because $m\avg f=\omega\int mf\,d\mu$. We insert $mE=e+mb$ and~\eqref{eq:b} into~\eqref{eq:energy}. Since $\dot m=\theta m$,
\begin{align}
\dot e&=-j-m\bigl(\tfrac13\theta E+B:P\bigr)-m\theta b-mb'\notag\\
&=-j-\tfrac43b\,\ell-\tfrac13\CC(\theta e)-\CC(mB:P) .\label{eq:e}
\end{align}
For the second line we wrote $E=b+e/m$ in~\eqref{eq:b} and in the line above, and collected the terms with $b$, with $e$ and with $B:P$.

\section{Smoothing in time}\label{sec:smoothing}

Equation~\eqref{eq:e} expresses $b\,\ell$ by the divergence $j$, the time derivative of a small quantity and small terms. We smooth it in time, so that the time derivative becomes small.

Fix a smooth even function $k\ge0$ on $\R$ with support in $(-1,1)$ and $\int k\,dy=1$. Let $0<\tau\le\eta$. For functions $g$ on $I_j$, or on $I_j\times\T$, let
\[
(\mathcal Ag)(t)=\int_{-1}^1k(y)\,g(t-\tau y)\,dy,\qquad t\in I_{j+1},
\]
at each fixed $x$. An integration by parts in $y$ gives
\begin{equation}\label{eq:dA}
\partial_t\mathcal Ag=\mathcal A\dot g=\frac1\tau\int_{-1}^1k'(y)\,g(t-\tau y)\,dy .
\end{equation}
Since $\mu$ does not depend on $t$, $\mathcal A$ commutes with the integration in $\mu$. By Minkowski's inequality, for functions $g$ on $I_j\times\T$,
\begin{equation}\label{eq:young}
\norm{\mathcal Ag}_{I_{j+1}}\le\norm g_{I_j},\qquad \norm{\partial_t\mathcal Ag}_{I_{j+1}}\lesssim\frac1\tau\norm g_{I_j} .
\end{equation}

\begin{lemma}\label{lem:strong}
For $0<\tau\le\eta$ we have $\displaystyle\norm{\mathcal Ae}_{I_3}\lesssim\frac{D\eps}\tau$ and $\displaystyle\norm{\mathcal A\dot e}_{I_3}\lesssim\frac{D\eps}{\tau^2}$.
\end{lemma}

\begin{proof}
Let $\Psi$ be a smooth function with support in $I_3\times\T$ and $\norm\Psi_{I_3}\le1$. These functions are dense in the unit ball of $L^2(I_3\times\T,dt\,d\mu)$. We extend $\Psi$ by zero to all times. Then $\mathcal A\Psi$ is smooth and has support in $I_2\times\T$. Since $k$ is even, Fubini's theorem gives
\[
\iint(\mathcal Ae)\,\Psi\,d\mu\,dt=\iint e\,\mathcal A\Psi\,d\mu\,dt,\qquad \iint(\mathcal A\dot e)\,\Psi\,d\mu\,dt=\iint\dot e\,\mathcal A\Psi\,d\mu\,dt=-\iint e\,\partial_t\mathcal A\Psi\,d\mu\,dt .
\]
The norms of $\mathcal A\Psi$, $\partial_t\mathcal A\Psi$ and $\partial_t^2\mathcal A\Psi$ are $\lesssim1$, $\lesssim\tau^{-1}$ and $\lesssim\tau^{-2}$. We apply Lemma~\ref{lem:weak} to $\Phi=\mathcal A\Psi$ and to $\Phi=\partial_t\mathcal A\Psi$, and use $\tau\le1$.
\end{proof}

From now on we assume $\eps\le\eps_0$ with $\eps_0$ from Lemma~\ref{lem:mean}. So $b\lesssim1$ and $b\gtrsim1$ on $I_0$, and the same holds for $\mathcal Ab$ on $I_1$. On $I_3$ let
\begin{equation}\label{eq:F}
F=-\frac3{4\,\mathcal Ab}\,\mathcal Aj .
\end{equation}
This is the part of $\ell$ that we remove with a potential. We have $\int F\,d\mu=0$.

\begin{lemma}\label{lem:source}
For $0<\tau\le\eta$ we have $\displaystyle\int_{I_3}\dual F^2\,dt\lesssim\eps^2$ and $\displaystyle\int_{I_3}\dual{\dot F}^2\,dt\lesssim\frac{\eps^2}{\tau^2}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:dual}, $\dual{j(t)}\lesssim\norm{q(t)}$. The dual norm does not depend on $t$. So the dual norms of $\mathcal Aj$ and $\tau\partial_t\mathcal Aj$ at the time $t\in I_3$ are $\lesssim\int_{-1}^1\norm{q(t-\tau y)}\,dy$ by~\eqref{eq:dA}, and the square of this has an integral over $I_3$ that is $\lesssim\norm q_{I_2}^2\lesssim\eps^2$. Moreover $|(\mathcal Ab)'|\lesssim\tau^{-1}$ by~\eqref{eq:dA}. With $\mathcal Ab\gtrsim1$ both claims follow.
\end{proof}

\begin{lemma}\label{lem:residual}
For $0<\tau\le\eta$ we have $\displaystyle\norm{\ell-F}_{I_3}^2\lesssim\tau+\frac{(D\eps)^2}{\tau^4}$.
\end{lemma}

\begin{proof}
We apply $\mathcal A$ to~\eqref{eq:e} and insert the result into $(\mathcal Ab)(\ell-F)=(\mathcal Ab)\ell+\frac34\mathcal Aj$. On $I_3$ this gives
\begin{equation}\label{eq:residual}
(\mathcal Ab)(\ell-F)=\bigl[(\mathcal Ab)\ell-\mathcal A(b\ell)\bigr]-\tfrac34\mathcal A\dot e-\tfrac14\mathcal A\,\CC(\theta e)-\tfrac34\mathcal A\,\CC(mB:P) .
\end{equation}
Here $\CC$ is evaluated at the time of integration. Since $\mathcal Ab\gtrsim1$, it is enough to estimate the four terms on the right in the norm of $I_3$. We show that they are
\[
\lesssim\sqrt\tau,\qquad \lesssim\frac{D\eps}{\tau^2},\qquad \lesssim\frac{D\eps}\tau+\sqrt\tau,\qquad \lesssim\frac\eps{\sqrt\tau} .
\]
This proves the lemma, because $\eps\le D\eps$ and $\tau\le1$. The second bound is in Lemma~\ref{lem:strong}.

\emph{First term.} On $I_0$ we have $|\ell|\lesssim1$. From $\avg\theta'=\avg{\dot\theta}+\avg{\theta^2}-\avg\theta^2$ we get
\[
\dot\ell=m\bigl(\theta\vt+\dot\theta-\avg\theta'\bigr),\qquad |\dot\ell|\lesssim1+\beta+\avg\beta .
\]
By Lemma~\ref{lem:bounds}, $\int_{I_0}\beta\,dt\le2M$ for each $x$, and $\int_{I_0}\avg\beta\,dt\lesssim\int\!\int_{I_0}\beta\,dt\,d\mu\lesssim1$. So $\int_{I_0}|\dot\ell|\,dt\lesssim1$ for each $x$. The first term is
\[
\int_{-1}^1k(y)\,b(t-\tau y)\bigl(\ell(t,x)-\ell(t-\tau y,x)\bigr)dy .
\]
So its absolute value is $\lesssim1$ and also $\lesssim\int_{t-\tau}^{t+\tau}|\dot\ell(u,x)|\,du$. The integral of the latter over $t\in I_3$ is at most $2\tau\int_{I_2}|\dot\ell|\,du\lesssim\tau$. Hence the integral of the square over $I_3$ is $\lesssim\tau$ for each $x$, and we integrate over $\mu$.

\emph{Third term.} We have no bound for $\dot\theta$ at single times, but only for its integral over time. First, $E\ge0$ gives $|e|\le mE+mb=e+2mb$. So on $I_2$
\begin{equation}\label{eq:abs}
\int|e|\,d\mu\le2\int mb\,d\mu\lesssim1,\qquad \mathcal A|e|\le\mathcal Ae+2\mathcal A(mb)\lesssim|\mathcal Ae|+1\ \text{ on }I_3 .
\end{equation}
For $t\in I_3$ let $R(t,x)=\int_{t-\tau}^{t+\tau}\beta(u,x)\,du$. Since $\dot\theta=-\beta$, we have $|\theta(t-\tau y,x)-\theta(t,x)|\le R(t,x)$ for $|y|\le1$. By Lemma~\ref{lem:bounds}, $R\le2M$ and $\int_{I_3}R\,dt\le2\tau\int_{I_2}\beta\,du\le4M\tau$ for each $x$. So $\norm R_{I_3}^2\lesssim\tau$. With~\eqref{eq:abs},
\[
|\mathcal A(\theta e)|\le M\,|\mathcal Ae|+R\,\mathcal A|e|\lesssim|\mathcal Ae|+R .
\]
By Lemma~\ref{lem:strong}, $\norm{\mathcal A(\theta e)}_{I_3}\lesssim D\eps/\tau+\sqrt\tau$. It remains to treat the means. Let $c(t)=\int\theta e\,d\mu$. Then $|c|\lesssim1$ on $I_2$ by~\eqref{eq:abs}, and
\[
\mathcal A\,\CC(\theta e)=\mathcal A(\theta e)-\mathcal A(\omega c),\qquad \mathcal A(\omega c)=\omega\,\mathcal Ac+\int_{-1}^1k(y)\bigl(\omega(t-\tau y,x)-\omega(t,x)\bigr)c(t-\tau y)\,dy .
\]
Since $\dot\omega=\omega\vt$ is $\lesssim1$ on $I_0$, the last integral is $\lesssim\tau$. Moreover $|\mathcal Ac|=|\int\mathcal A(\theta e)\,d\mu|\le\norm{\mathcal A(\theta e)(t)}$. So the norm of $\mathcal A(\omega c)$ is $\lesssim\norm{\mathcal A(\theta e)}_{I_3}+\tau$.

\emph{Fourth term.} Let $f(t,x)=\int_{-1}^1k(y)\,(|B||P|)(t-\tau y,x)\,dy$. At each $x$ the Cauchy--Schwarz inequality in time and Lemma~\ref{lem:bounds} give
\[
f(t,x)\lesssim\frac1\tau\Bigl(\int_{I_2}|B|^2du\Bigr)^{1/2}\Bigl(\int_{t-\tau}^{t+\tau}|P|^2du\Bigr)^{1/2}\lesssim\frac1\tau\Bigl(\int_{t-\tau}^{t+\tau}|P(u,x)|^2du\Bigr)^{1/2} .
\]
We square this and integrate over $t\in I_3$ and $\mu$. This gives $\norm f_{I_3}^2\lesssim\tau^{-2}\cdot\tau\norm P_{I_2}^2\lesssim\eps^2/\tau$. Since $m$ and $\omega$ are $\lesssim1$, we have $|\mathcal A\,\CC(mB:P)|\lesssim f+\int f\,d\mu$. So the fourth term is $\lesssim\norm f_{I_3}$.
\end{proof}

In the last step we take the integral over time first, at each $x$. In this way the bound for the time integral of $|B|^2$ is enough, and no bound for the maximum of $|B|$ or $|P|$ is needed.

\section{Proofs of the theorems}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $x_0=D\eps$. First let $\eps\le\eps_0$ and $0<\tau\le\eta$. Let $z$ be the potential of the function $F$ in~\eqref{eq:F} on $I_3$. So $m\Delta z=F$ and $m(\vt-\Delta z)=\ell-F$. By Lemma~\ref{lem:source}, $\GG\lesssim\eps$ and $\HH\lesssim\eps/\tau$ in Lemma~\ref{lem:potential} for $(I_3,I_4)$. Let $\psi=\chi/W$. Its support is in $I_4$, and $\sup|\psi|+\sup|\psi'|\lesssim1$, because $W\ge\Lambda^{-1}$ and $|W'|\le MW$ on $I_0$. So~\eqref{eq:ricci} gives
\[
\Bigl|\int\psi\int m\Ric(dz,dz)\,d\mu\,dt\Bigr|\lesssim\GG^2+\GG^{1/2}\HH^{3/2}\lesssim\frac{\eps^2}{\tau^{3/2}} .
\]
Moreover, $\gamma\lesssim1$ by Lemma~\ref{lem:mean}, and $\norm{dz}_{I_3}\lesssim\GG$. So
\[
2\gamma\Bigl|\int\psi\int m\,q^iz_i\,d\mu\,dt\Bigr|\lesssim\norm q_{I_3}\norm{dz}_{I_3}\lesssim\eps^2 .
\]
We take Lemma~\ref{lem:square} with $\gamma$ in place of $s$, drop the last square, multiply by $\psi\ge0$ and integrate over $t$. By Lemma~\ref{lem:residual} and $\eps\le x_0$ we get
\begin{align}
\int_0^1\chi\,Q\,dt&\le\frac23\int\psi\int\frac{(\ell-F)^2}m\,d\mu\,dt-\int\psi\int m\Ric(dz,dz)\,d\mu\,dt-2\gamma\int\psi\int m\,q^iz_i\,d\mu\,dt\notag\\
&\le K_0\Bigl(\tau+\frac{x_0^2}{\tau^4}\Bigr)\label{eq:final}
\end{align}
for all $\tau\in(0,\eta]$, where $K_0$ depends only on $\chi$ and $\kappa$.

Let $x_1=\min(\eps_0,\eta^{5/2})$. If $x_0=0$, then $\eps=0$, and we let $\tau\to0$ in~\eqref{eq:final} and get $\int\chi Q\,dt\le0$. If $0<x_0\le x_1$, then $\eps\le x_0\le\eps_0$ and $\tau=x_0^{2/5}\le\eta$. With this choice $x_0^2/\tau^4=x_0^{2-8/5}=x_0^{2/5}$, and the right side of~\eqref{eq:final} is $2K_0\,x_0^{2/5}$. If $x_0>x_1$, we use $Q\le\frac23\avg{\vt^2}\le\frac23\avg{\theta^2}\le\frac23M^2$ on the support of $\chi$, which holds for every $\eps$. So $\int\chi Q\,dt\le\frac23M^2x_1^{-2/5}\bigl(\int\chi\,dt\bigr)\,x_0^{2/5}$. This proves the first bound with $K=1+2K_0+M^2x_1^{-2/5}\int\chi\,dt$. The second one follows from~\eqref{eq:buchert}, since $\rho\ge0$ and $E\ge0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Let $K$ be the constant in Theorem~\ref{thm:main} and $K'=(K/\eta_0)^5$. If $D\ge1$ is a Poincar\'e constant of the slice $t=1/2$, then $\eta_0\le K(D\eps)^{2/5}$. The fifth power of this is $(\eta_0/K)^5\le D^2\eps^2$, which is~(a). For~(b) let $K'\eps^2<\lambda\le1$ and $D=\lambda^{-1/2}\ge1$. Then $D^{-2}=\lambda>K'\eps^2$, so by~(a) this $D$ is not a Poincar\'e constant. Hence there is a smooth function $f$ with $\Var f>\lambda^{-1}\avg{|\nabla f|^2}\ge0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:no}]
(a) Suppose that there is such a sequence. Let $\chi$ be a cutoff with support in $(t_0,t_1)$ that is not identically zero. Theorem~\ref{thm:main} gives for all $n$
\[
3\alpha\int_0^1\chi\,dt\le3\int_0^1\chi\,\frac{a_n''}{a_n}\,dt\le K(D_n\eps_n)^{2/5} .
\]
Here $K$ does not depend on $n$. The right side tends to zero, and the left side is a positive constant. This is a contradiction.

(b) First let $h$ be any metric with $c_0|v|^2\le h_{ij}v^iv^j\le c_1|v|^2$. Then $c_0^{3/2}\le J\le c_1^{3/2}$ and $h^{ij}\xi_i\xi_j\ge c_1^{-1}|\xi|^2$. Let $f$ be a smooth function on $\T$ and $f_0=\int f\,dx$. By Fourier series, $\int(f-f_0)^2dx\le\frac1{4\pi^2}\int|\partial f|^2\,dx$, where $|\partial f|$ is the Euclidean length. The variance is the smallest mean squared distance to a constant, so on the slice $t=1/2$
\[
V\Var f\le\int(f-f_0)^2J\,dx\le\frac{c_1^{3/2}}{4\pi^2}\int|\partial f|^2\,dx\le\frac{c_1^{5/2}}{4\pi^2c_0^{3/2}}\int|\nabla f|^2J\,dx .
\]
So there is a Poincar\'e constant $D\ge1$ that depends only on $c_0$ and $c_1$, namely
\begin{equation}\label{eq:D}
D^2=\max\Bigl(1,\frac{c_1^{5/2}}{4\pi^2c_0^{3/2}}\Bigr).
\end{equation}

Now suppose that there is a sequence as in~(b). Then $D\eps_n\to0$. Since $V\le c_1^{3/2}$, we have $a_n\le c_1^{1/2}$. So in both cases of~(iii), $a_n''/a_n\ge\alpha'$ with $\alpha'=\min(\alpha,\alpha c_1^{-1/2})>0$. This contradicts~(a) with $\alpha'$ in place of $\alpha$ and $D_n=D$.
\end{proof}

\section{The explicit solutions}\label{sec:examples}

\begin{proof}[Proof of Proposition~\ref{prop:examples}]
Let $h=\diag(h_1,h_2,h_3)$ depend only on $t$. Then the spatial Christoffel symbols and $\Ric$ vanish, and $B=\diag(b_1,b_2,b_3)$ with $b_i=\dot h_i/(2h_i)$. Let $q=0$ and let $P=\diag(P_1,P_2,P_3)$ and $E$ depend only on $t$. By Section~\ref{sec:identities} the field equations~\eqref{eq:einstein} are
\begin{equation}\label{eq:bianchi}
-\dot\theta-\sum_ib_i^2=4\pi G\rho+sE,\qquad \dot b_i+\theta b_i=4\pi G\rho+\tfrac s3E+sP_i\quad(i=1,2,3),
\end{equation}
\eqref{eq:flux} holds, and with $\dot w=\theta w$ equation~\eqref{eq:energy} is
\begin{equation}\label{eq:energyB}
\dot E+\tfrac43\theta E+\sum_ib_iP_i=0 .
\end{equation}

In our case $J=r^{3/2}$ and
\[
b_1=\frac1{2r}+\delta r^{-3/4},\qquad b_2=\frac1{2r}-\delta r^{-3/4},\qquad b_3=\frac1{2r},\qquad \theta=\frac3{2r} .
\]
Moreover
\[
4\pi G\rho=\delta^2r^{-3/2},\qquad sE=\tfrac34r^{-2}-3\delta^2r^{-3/2},\qquad sP_1=-sP_2=\tfrac34\delta r^{-7/4},\qquad P_3=0 .
\]
The left side of the first equation in~\eqref{eq:bianchi} is $\frac32r^{-2}-\frac34r^{-2}-2\delta^2r^{-3/2}$, and this is $4\pi G\rho+sE$. In the other equations, the part $\frac1{2r}$ of $b_i$ contributes $-\frac12r^{-2}+\frac34r^{-2}=\frac14r^{-2}$ to the left side, and the part $\pm\delta r^{-3/4}$ contributes $\pm(-\frac34+\frac32)\delta r^{-7/4}=\pm\frac34\delta r^{-7/4}$. On the right side $4\pi G\rho+\frac s3E=\frac14r^{-2}$. So~\eqref{eq:bianchi} holds. In~\eqref{eq:energyB}, multiplied by $s$, the terms without $\delta$ are $-\frac32r^{-3}+\frac32r^{-3}=0$, and the others are
\[
\bigl(\tfrac92-6+\tfrac32\bigr)\delta^2r^{-5/2}=0 .
\]
The tensor $P$ is trace-free. So~\eqref{eq:radiation} and~\eqref{eq:einstein} hold, also at $t=0$ and $t=1$.

Let $y=\delta r^{1/4}$. Since $r\le2$ and $2^{1/4}<1.2$, we have $0\le y\le0.3$. So
\[
sr^2E=\tfrac34-3y^2\ge0.48,\qquad sr^2|P|=\tfrac{3\sqrt2}4\,y\le0.32<0.8\cdot0.48\le\sqrt{\tfrac23}\,sr^2E .
\]
This gives $E>0$ and $|P|\le\sqrt{2/3}\,E$. So we have a solution with $\kappa=\sqrt{2/3}$. Since $8\delta r^{1/4}\le2.4$ and $e^{2.4}<12$, the entries of $h$ lie between $c_0=\frac1{12}$ and $c_1=24$, and~\eqref{eq:D} gives a Poincar\'e constant $D$ for all of them.

Finally, $|P|^2=\frac98\delta^2s^{-2}r^{-7/2}$ and $J(1/2)=(\frac32)^{3/2}$, so
\[
\st P^2=\Bigl(\frac23\Bigr)^{3/2}\int_1^2\frac{9\delta^2}{8s^2}\,r^{-7/2}r^{3/2}\,dr=\Bigl(\frac23\Bigr)^{3/2}\frac{9\delta^2}{16s^2},\qquad \st P=\frac{3\delta}{4s}\Bigl(\frac23\Bigr)^{3/4} .
\]
With $(\frac23)^{3/2}=\frac{2\sqrt6}9$ we get $sE_*=\frac13-3\delta^2\cdot\frac{2\sqrt6}9=\frac13(1-2\sqrt6\,\delta^2)$. Since $3(\frac23)^{3/4}=24^{1/4}$,
\[
\eps=\frac{\st P}{E_*}=\frac{9\delta}4\Bigl(\frac23\Bigr)^{3/4}\frac1{1-2\sqrt6\,\delta^2}=\frac{3\cdot24^{1/4}\,\delta}{4-8\sqrt6\,\delta^2} .
\]
For $\delta\le\frac14$ the denominator is larger than $2.7$, and $24^{1/4}<2.3$, so $\eps\le3\delta$. For $\delta>0$ we have $\eps>0$ and $\rho>0$.
\end{proof}

Since $\theta$ is constant on slices and $\sigma=\diag(\delta,-\delta,0)\,r^{-3/4}$, the backreaction is $Q=-|\sigma|^2=-2\delta^2r^{-3/2}$, as stated in the introduction.

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
All results of this paper that are stated as theorems or propositions, and equation~\eqref{eq:buchert}, have been proved in Lean~4 (version 4.35.0) with Mathlib. The proofs are in two files. The file \texttt{QuietSkiesMore.lean} has 4,743 lines and imports Mathlib and \texttt{QuietSkies}. The file \texttt{QuietSkies.lean} has 6,815 lines and imports only Mathlib. It contains the definitions, much of the machinery, and weaker theorems. The file \texttt{Challenge/QuietSkiesMore.lean} contains the statements. In the namespace \texttt{QuietSkies},
\begin{itemize}
\item \texttt{averaged\_acceleration} is~\eqref{eq:buchert} together with $3a''/a\le Q$,
\item \texttt{strong\_backreaction\_bound} is Theorem~\ref{thm:main},
\item \texttt{strong\_gap\_closes} is Theorem~\ref{thm:gap},
\item \texttt{no\_acceleration\_sequence} is Theorem~\ref{thm:no}(a) and \texttt{no\_acceleration\_comparable} is~(b), and
\item \texttt{gravitating\_examples} is Proposition~\ref{prop:examples}.
\end{itemize}
One more theorem, \texttt{admissible\_included}, connects the two files: it says that the solutions considered in \texttt{QuietSkies.lean}, with test radiation whose energy density and stress are bounded and whose mean energy density is at least $c>0$ on every slice, are solutions in the sense of this paper with $s=0$, and that $\eps\le(\st q+\st P)/c$ for them. The files are in the commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/ad6fcbe1f646a67e42e19420799daa5339f43a8b}{\texttt{ad6fcbe1f646}} of the repository
\begin{center}
\url{https://github.com/cozuya/coldharvest-lean-proofs}.
\end{center}
The proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formal statements have the same hypotheses and conclusions as those in this paper, with one exception. In Lean $\kappa$ may be any real number. This is not more general in substance: for $s=0$ the condition on $P$ is not used, and for $s>0$ and $\kappa<0$ there is no solution, because $|P|\le\kappa E$ would give $E=0$. The statements differ in form as follows. All tensors are given by their components in the coordinates $(t,x)$, as functions on $\R\times\R^3$ with period $1$ in each $x^i$. Smoothness up to both ends means that derivatives of every order exist on the closed slab $0\le t\le1$. The values for other $t$ are arbitrary. For this reason the equations~\eqref{eq:einstein} and $\nabla_bT^{ab}=0$ are required for $0<t<1$ only. At the ends they then hold by continuity, with one-sided time derivatives. The field equations are stated as~\eqref{eq:einstein}, with the formula for the Ricci tensor in coordinates. The squared shear is $\sigma^i{}_j\sigma^j{}_i$.

The following have not been formalized: the description of the best Poincar\'e constant by $\lambda_1$, the step from the temperature to $\eps$ and the bound $|P|\le\sqrt{2/3}\,E$ for photons, the exact values of $\eps$ and $Q$ after Proposition~\ref{prop:examples}, and the comparisons with the literature.

The Lean proof follows the same route, with these differences. It does not use exact solutions of~\eqref{eq:potential}. It constructs smooth approximate solutions with a continuity argument and trigonometric kernels, and lets the error tend to zero. It works with pairings against test functions in place of the dual norm. It smooths in time with two averages over short intervals that look forward in time, in place of a convolution with an even kernel, and uses the corresponding averages backward in time in the proof of Lemma~\ref{lem:strong}. For the flat torus it uses the Poincar\'e inequality with the constant $3/2$ in place of $1/(4\pi^2)$.

\subsection*{Use of AI}
The mathematics in this paper that goes beyond the cited literature was produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was shown summaries of recent preprints from other fields, each of which says that something cannot be known or told apart. It was asked to carry the lesson to a place where other people rely on such knowledge. It asked the question of this paper. It started from a paper of C.~Wang and Z.~Wang~\cite{WW26} on scalar curvature bounds in the sense of distributions and the volumes of small balls, which shows among other things that nearly matching metrics can behave differently in a volume test if too few derivatives are controlled.
\item Another session of GPT-6.3 Astra searched for earlier work on the question and sketched a negative answer under the assumption of bounded stretching.
\item Chris Ozols later asked GPT-6.3 Astra for the strongest next steps from earlier unfinished results. It found a bound without that assumption and wrote a proof.
\item GPT-6.2 Sol (OpenAI) and Claude Fable 5.2 (Anthropic) each checked that proof in separate sessions.
\item Chris Ozols showed an earlier draft of this paper, with a weaker bound for test radiation, to another session of GPT-6.3 Astra. It found the bounds of Theorems~\ref{thm:main} and~\ref{thm:gap}, the weaker conditions on the radiation and the extension to radiation that gravitates, and wrote proofs for them.
\item Claude Opus 5.6 (Anthropic) checked these proofs, wrote the formal statements, a detailed proof for them, which changes some steps, and the Lean proofs. GPT-6.2 Sol criticized the statements.
\item GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work on the results.
\item Claude Opus 5.6 wrote the text of this paper, and Claude Fable 5.2 and GPT-6.3 Astra checked the drafts.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:main} or Theorem~\ref{thm:gap} in searches through January 5, 2027, but those searches were not exhaustive. Theorem~\ref{thm:gap} is a short consequence of Theorem~\ref{thm:main}, and under bounds on derivatives a similar rate, in terms of bounds for the multipoles at every point, follows from an estimate like the one in~\cite{MES95}, as described in the introduction. Theorem~\ref{thm:no} is a short consequence of Theorem~\ref{thm:main} too, and Maeda~\cite{Mae26a} has a related theorem. Equation~\eqref{eq:buchert} and the case $\eps=0$ are known. A preprint of Gebbie~\cite{Geb26} on nearly isotropic radiation is under restricted access. We could read only its public description, which announces conditional bounds on shear, vorticity, Weyl curvature and density gradients, so we cannot exclude that it contains a related statement. We know~\cite{EGS68} and~\cite{SME95} only from later papers, and~\cite{BMR20} only from its abstract.

\end{document}